\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1in,top=0.82in,bottom=0.90in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathpazo}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Multi-use Digital Signatures},
  pdfauthor={Ishaun Datta, Soumik Ghosh, and Pradeep Niroula}}
\newcommand{\aff}[1]{\raisebox{0.55ex}{\scriptsize #1}}
\newcommand{\otoc}{\mathrm{OTOC}}
\newcommand{\RDM}{\mathop{\mathbf{RDM}}\nolimits}
\newcommand{\ket}[1]{\lvert #1\rangle}

\newcommand{\WJL}[1]{#1}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{14pt plus 2pt}{6pt}{\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{10pt plus 2pt}{4pt}{\normalsize\bfseries}}
\makeatother
\definecolor{protocolblue}{HTML}{315D85}
\newcounter{protocol}
\newsavebox{\protocolbox}
\newenvironment{protocol}[1]{%
  \par\smallskip\noindent
  \refstepcounter{protocol}%
  \begin{lrbox}{\protocolbox}%
  \begin{minipage}{\dimexpr\linewidth-20pt-.65pt\relax}
  \setlength{\parskip}{4pt}
  \textbf{Protocol \theprotocol\quad #1}\par
}{%
  \end{minipage}\end{lrbox}%
  \tikz{\node[draw=protocolblue,fill=protocolblue!3,
    line width=.65pt,rounded corners=4pt,
    inner xsep=10pt,inner ysep=8pt,outer sep=0pt]
    {\usebox{\protocolbox}};}\par\smallskip
}
\theoremstyle{definition}
\newtheorem{assumption}{Assumption}
\newtheorem{theorem}{Theorem}

\begin{document}
\begin{center}
{\LARGE\bfseries Multi-use Digital Signatures in MicroCrypt\par}
\vspace{11pt}
{\large Ishaun Datta\aff{1,4}, Soumik Ghosh\aff{2,3}, Wonjun Lee\aff{2,5}, and Pradeep Niroula\aff{4}\par}
\vspace{4pt}
{\small \aff{1}\,Columbia University \qquad \aff{2}\,Massachusetts Institute of Technology\\[2pt]
\aff{3}\,University of California, Berkeley \qquad \aff{4}\,Magic State Labs \\[2pt]
\aff{5} Korea Advanced Institute of Science and Technology\par}
\end{center}
\vspace{5pt}
\begin{abstract}
In this note, we propose a simple multi-use digital signature scheme with classical public and
private keys generated and verified in quantum polynomial time, classical signatures, and solely classical communication. 
In our scheme, a \(\lambda\)-bit public key can authenticate
\(\operatorname{poly}(\lambda)\) {message bits}.
The scheme is a Merkle-tree based extension of Lamport
signatures~\cite{lamport,merkle89} without assuming classical one-way functions.
In lieu of one-way functions, our main security conjecture is that, given \WJL{the reduced density matrix of a particular log-sized subsystem in a time-evolved, randomly sampled initial product state under slow-relaxing one-dimensional Hamiltonian dynamics}, it is
computationally hard even for a quantum adversary to find \WJL{a description on dynamics}
that generates \WJL{the reduced density matrix} to within a sufficiently small additive error \WJL{in trace distance}. 
Thus, our scheme gives a candidate framework for multi-use signatures in MicroCrypt with the prospect of near-term applicability. We also adapt the construction of Goldin and Morimae~\cite{gm26} to obtain
public-key encryption with single-use quantum public keys from our multi-use signatures.
\end{abstract}
\vspace{5pt}

\section{Introduction}

Classical cryptography rests on computational assumptions that face
increasing scrutiny with the advent of AI-assisted cryptanalysis ~\cite{cirg}. These advances motivate cryptographic foundations
based on different sources of computational intractability. We ask whether recent quantum
experiments can give rise to new cryptography even if classical one-way
functions (OWFs) do not exist, potentially even when
\(\mathsf P=\mathsf{NP}\). This possibility is central to MicroCrypt; for example, see~\cite{bmmmy25,bny25,gkt26a,gkt26b,ceghls26,kqst,kqt,cakan26}. 

Out of the plethora of cryptographic primitives, one simple and useful one is a digital signature. Roughly speaking, a digital signature helps authenticate a communication channel between two parties, a goal that is relevant to many applications, including quantum key distribution~\cite{bb84}.

\subsection{Instantiating digital signatures}
We have taken steps towards instantiating secure digital signatures whose security does not rely on the existence of classical one-way functions. Fefferman, Ghosh, Sinha, and Yuen construct one-time signatures
from learning assumptions~\cite{fgsy}. However, their scheme needs quantum public keys and a quantum network to distribute those keys. Niroula et al.\ use classical shadows
to obtain classical public keys, but their verification requires
classical computation exponential in the number of qubits~\cite{shadows}. Moreover, both of these schemes are single-use --- if we want to sign a second bit, we need to resample and distribute the public key.

Ever since Google's random circuit sampling experiment in 2019~\cite{arute19},
there have been many other experiments exploring quantum advantage with
more structure~\cite{google,peaked25,martiel26}.
In particular, \WJL{out-of-time-order correlators (OTOCs) have been proposed
as a way to demonstrate quantumly verifiable quantum advantage}~\cite{google,ghotoc26}---however,
recent classical simulations of OTOCs suggest that these claims may need
to be reevaluated; for example, see~\cite{liu,lewis,bermejo2026,cardenes2026}. One immediate question to ask is whether other regimes of quantum many-body dynamics give us quantum cryptographic protocols with richer features than before.

We propose slowly relaxing dynamics in one dimension as a promising candidate, where information spreading may occur on much shorter time scales than local relaxation~\cite{Lux2014,yao2016,Balasubramanian2024}. Our proposal is also experimentally feasible, as it requires only forward time evolution of geometrically local Hamiltonians and measurements on a log-sized subsystem.

\subsection{Our contribution}
In this work, we give one such example by building a multi-use digital
signature protocol using \WJL{the reduced density matrix (RDM) of a log-sized subsystem after local time evolution.}
Our scheme supports purely classical communication, and verification runs in quantum polynomial time. 

Our key observation is that it is plausibly hard to find a consistent
\WJL{description of dynamics, including the initial state, the Hamiltonian, and the evolution time, given the reduced density matrix. Computing it to} the
required precision \WJL{in trace distance} from the description is efficient on a quantum computer. 
\WJL{Depending on interaction strengths and evolution times, this task appears to be hard classically, as it entails learning a compatible local Hamiltonian from significantly restricted access to the dynamics: a single initial state, a single forward evolution time, and measurements on a log-sized subsystem~\cite{Pradenne2026}.}
Together, these observations suggest that our assumptions may be independent of the existence
of classical one-way functions, making the scheme a candidate for
MicroCrypt. 

Our overall protocol is directly inspired by the Lamport signature scheme
and the corresponding extension to multiple signing rounds using Merkle
trees~\cite{lamport,merkle89}. The conceptual novelty is
just in replacing the one-way function needed in these protocols with an
RDM-based mapping.

Nonetheless, in the sections below, we give the full scheme for the sake of
completeness. We first state our hardness assumptions. We then describe the
one-round scheme and its two-round extension based on a Merkle tree. Finally,
we sketch the general scheme with the full tree.

\section{Log-local subsystem and hardness conjectures}\label{sec:hardness}
Given a classical description of the reduced density matrix of a log-sized subsystem, can one find any admissible initial product state whose time evolution reproduces the true density matrix to a prescribed accuracy?

\subsection{Generating log-local subsystem}
Consider a one-dimensional lattice of $n$ sites with a constant number of qubits per site. Choose a local Hamiltonian $H$ on the lattice, an initial product state $\psi$, a possibly non-contiguous subsystem $A$ with $|A|\leq O(\log n)$, and an evolution time $t\leq \mathrm{poly}(n)$, which have an efficient description $x=(H,\psi,t)$. Alice prepares $\psi$ and applies $e^{-iHt}$ to get 
\[
    \rho_A(x) = \operatorname{tr}_{A^c}(e^{-iHt}|\psi\rangle\langle\psi|e^{iHt}).
\]
Then, Alice measures $\rho_A(x)$ with a random Pauli basis and constructs a shadow estimator~\cite{Huang2020}. Repeating the experiment gives classical estimates for $\rho_A(x)$.

\paragraph{Constructing a classical description.}
Alice publishes the classical description of $\rho_A(x)$ in $d_A\times d_A$ array, $\RDM_A(x)$, with the dimension $d_A$ of the subsystem $A$. Hereafter, we drop the subscript $A$ from $\rho_A(x)$ and $\RDM_A(x)$ for simplicity. $\RDM(x)$ is the statistical mean of Alice's shadow estimators in the computational basis. Alice can implement the evolution operator $e^{-iHt}$ using a natural Hamiltonian evolution or a digital Hamiltonian evolution algorithm~\cite{Haah2018} in polynomial time. For a prescribed inverse-polynomial accuracy $\epsilon=n^{-\alpha}$ for some fixed constant $\alpha>0$ and failure probability $\eta=2^{-n}$, Alice conducts $N = \mathrm{poly}(n,1/\epsilon,\log(1/\eta))$ independent experiments to ensure that
\[
    \Pr\left[D(\RDM(x),\rho(x))\leq \frac{\epsilon}{3}\right]\geq 1-\eta.
\]

\paragraph{Inverse problem}
Fix the tolerance $\epsilon$ and the measurement budget $N$ above. Given $\RDM(x)$ and the public specification of $A$, find any legal $x'$ such that
\[
    D(\RDM(x),\RDM(x'))\leq \frac{1}{2}\epsilon,
\]
where $D(\cdot,\cdot)$ is the trace distance.

\subsection{Candidate systems}\label{sec:candidate}

\paragraph{Hamiltonian}
Consider a periodic ladder of $n$ rungs:
\[
    H = \sum_{i=1}^n [S^+_i S^-_{i+1} + S^-_i S^+_{i+1} + J'(\sigma^+_i\sigma^-_{i+1}+\sigma^-_i\sigma^+_{i+1})+J_z S^z_i \sigma^z_i].
\]
Each rung has two spin-1/2 degrees of freedom with operators $S_i$ and $\sigma_i$, with $+$, $-$ denoting raising and lowering. The $J_z$ term couples the fast $S$ leg to the slow $\sigma$ leg. This Hamiltonian exhibits quasi-many-body localization (qMBL) at intermediate times as a consequence of these couplings~\cite{yao2016}. We choose $J_z>1$ and positive $J'\leq o(1)$ such that $\Omega(n/J')\leq t\leq O(J_z/(J')^2)$. We measure both spins on each of $k=\Theta(\log n)$ rungs. We take
\[
    A = \left\{1+\left\lfloor\frac{jn}{k}\right\rfloor\,:\,j=0,\dots,k-1\right\}.
\]

\paragraph{Initial state}
Let $\mathcal{S}$ be a public finite set of efficiently preparable single-spin states. For this ladder, $\mathcal{D}_n$ is a publicly specified, efficiently samplable distribution over $\mathcal{S}^{2n}$. Write
\[
    s=(\phi_1,\dots,\phi_n,\chi_1,\dots,\chi_n)\in\mathcal{S}^{2n}.
\]
The initial state is $|\psi(s)\rangle=\bigotimes_{i=1}^n|\phi_i\rangle\otimes |\chi_i\rangle$. The distribution may depend on $H$, $t$, and $A$. We consider initial product states with the same mean energy, the identical joint distributions of the conserved total magnetizations $\sum_{i=1}^n S_j^z$ and $\sum_{i=1}^n\sigma^z_j$, and the same initial product states on $A$. Any dependence of $\rho(x)$ with $x=(H,s,t)$ must therefore arise from dynamics.

\paragraph{Why use qMBL dynamics?}
If a system thermalizes quickly, then $\rho(x)$ becomes independent of the initial state $\psi$. This allows anyone to reproduce it without knowing Alice's secret. Conversely, if a system is non-interacting or strongly localized, then its dynamics is classically efficiently simulable. This breaks the secret if $\mathsf P = \mathsf{NP}$. A promising regime is one in which entanglement grows rapidly while local observables relax slowly. The qMBL Hamiltonian is expected to generate such dynamics. Its dynamics initially exhibit localization, which is expected to break down at intermediate polynomial times~\cite{yao2016}. 

Generic chaotic dynamics present two potential obstructions. First, exponential relaxation suppresses locally detectable information about the initial state at time beyond logarithmic scales, whereas one-dimensional local Hamiltonian dynamics up to logarithmic times can be efficiently simulated classically. Second, recent advances in classical simulation suggest that quantum chaos itself may facilitate the efficient classical estimation of certain observables, including OTOCs in one-dimensional random quantum circuits~\cite{lewis,liu}. Our choice of dynamics is intended to circumvent these concerns.

\paragraph{Alternatives}
We suggest two alternative classes of constrained one-dimensional dynamics. The first class consists of glassy spin chains, where kinetic constraints can generate exponentially long relaxation times~\cite{Balasubramanian2024}. The second class consists of chaotic systems with conservation laws, which may extend the lifetime of locally detectable information through algebraic relaxation, not exponential relaxation~\cite{Lux2014}. 

\subsection{Hardness conjectures}
\begin{assumption}[Classical estimation]\label{ass:forward}
    There exists a constant $\alpha>0$ such that given the Hamiltonian $H$, the evolution time $t$, and the subsystem $A$, and $s\sim\mathcal{D}_n$, no classical probabilistic polynomial-time algorithm can produce a classical description of a state from $x=(H,\psi(s),t)$ and $A$ that approximates $\RDM(x)$ in $n^{-\alpha}$ trace distance with non-negligible probability.
\end{assumption}
\begin{assumption}[Quantum inversion]\label{ass:inverse}
    There exists a constant $\alpha>0$ such that given the subsystem $A$, the set $\mathcal{S}_n$ of admissible secrets on initial states, their sampling distribution $\mathcal{D}_n$, and $\RDM(x)$ with $x=(H,\psi(s),t)$ and $s\sim\mathcal{D}_n$, no quantum polynomial-time algorithm can find an admissible $x'=(H',s',t')$ such that 
    \[
        D(\RDM(x),\RDM(x'))\leq \frac{1}{2} n^{-\alpha}
    \]
    with non-negligible probability.
\end{assumption}
Both assumptions concern average-case hardness at a fixed inverse-polynomial accuracy. In the classical estimation assumption, the probability is taken over the choice of the initial state secret $s$ and the randomness of the algorithm. In the quantum inversion assumption, the probability additionally includes the measurement outcomes used to construct $\RDM(x)$ and $\RDM(x')$.

The known impossibility result for one-way state generators with $O(\log n)$-qubit outputs~\cite{hhan2025} does not directly exclude our construction, since verification uses a classical description obtained from polynomially many independent state preparations. Furthermore, existing $\mathsf{NP}$-assisted learning results for pure states~\cite{gkt26a} assume that amplitudes in the computational basis can be efficiently computed classically from a candidate secret. Although an explicitly given density matrix of polynomial dimension can be efficiently purified, computing the amplitudes of such a purification from the secret alone would already permit efficient classical estimation of the reduced density matrix, contradicting the classical estimation assumption.

\paragraph{Required complexity class separation}
If $\mathsf P=\mathsf{NP}$, the quantum inversion assumption requires $\mathsf{PromiseBQP}\neq \mathsf{PromiseP}$. To see this, suppose that Alice publishes $\RDM(x)$. Given a candidate secret $x'$, consider the following promise problem:
\begin{itemize}
    \item Yes: Bob accepts $x'$ with probability at least $2/3$.
    \item No: Bob rejects $x'$ with probability at least $2/3$.
\end{itemize}
For intermediate acceptance probabilities, either answer is allowed. This problem belongs to $\mathsf{PromiseBQP}$. Now, suppose that $\mathsf{PromiseBQP}=\mathsf{PromiseP}$. Then, there exists a deterministic classical polynomial-time algorithm that correctly
distinguishes the YES and NO instances. Although its behavior outside the promise is arbitrary, every candidate it accepts
has verification probability greater than $1/3$. Under $\mathsf{P}=\mathsf{NP}$, a polynomial-length witness for a polynomial-time decidable relation can be found in classical polynomial time whenever one exists. By the accuracy guarantee of the classical shadow estimator, Alice's original secret $s$ satisfies the YES condition with probability at least $1-\eta$ over the choice of $x$ and Alice's measurement outcomes with $\eta=2^{-n}$. Consequently, the average inversion success probability is at least $(1-\eta)/3$, contradicting the quantum inversion assumption.

\paragraph{Hamiltonian learning.}
The inversion of $\RDM(x)$ can be reformulated as learning an unknown local Hamiltonian. In our formulation, the Hamiltonian $H$, the evolution time $t$, and the description $s$ on the initial product state $|\psi(s)\rangle$ are private. However, we can make the evolution time and the initial state public by transferring their secret dependence to $H$. Since $|\psi(s)\rangle$ in $A$ does not have any secret, we can write $|\psi(s)\rangle=V_s|\psi_0\rangle$ for a fixed public product state $|\psi_0\rangle$ and a product $V_s$ of on-site unitaries acting trivially on $A$. For a public evolution time $T$, setting $H'=(t/T)V_s^\dagger H V_s$ gives $V_se^{-iH'T}=e^{-iHt}V_s$. Tracing out $A^c$ removes the final $V_s$. Thus, the evolution time and the initial product state can be fixed and made public. Consequently, if there exists an efficient inversion algorithm, then the same algorithm can be used to efficiently learning $H'$. We emphasize that this inversion problem only provides log-local information on the single forward-evolved state. After time evolution, local measurement outcomes depend on many unknown Hamiltonian parameters. Therefore, finding a compatible set of parameters may be computationally challenging, specifically when we can only access a log-sized subsystem at fixed time, starting from a single initial state. 

This connection demonstrates a win-win structure in studying the inversion problem. If the inversion problem is computationally hard, it provides a candidate one-way function with efficient quantum verification. Conversely, if there exists an efficient inversion algorithm, it provides a new approach to learning a compatible local Hamiltonian from significantly restricted information, namely, measurements of a log-size subsystem
at a single evolution time.

\section{Digital signature protocols}\label{sec:protocols}

We are now ready to state our digital signature protocol. It is a simple
extension of the Lamport and Merkle signature schemes~\cite{lamport,merkle89}.

\textbf{Signing one bit.} Alice samples two independent descriptions \(x_0,x_1\)
of the form \(x=(H,\psi(s),t)\) from Section~\ref{sec:hardness}.
She publishes \(\RDM(x_0)\) and \(\RDM(x_1)\)
for the same subsystem \(A\). To sign \(b\), she sends \(b\) and \(x_b\).
She uses the pair only once.

Bob checks that \(x_b\) is admissible and uses it to estimate \(\rho(x_b)\).
He accepts if his estimate is within trace distance \(\epsilon/2\) of the
published \(\RDM(x_b)\).\footnote{We choose \(N\) in Section~\ref{sec:hardness}
so that each estimate has error at most \(\epsilon/4\) except with probability
\(\eta\). The two estimates then agree to within \(\epsilon/2\) by the triangle inequality.}

\subsection{Two-bit signatures}
Say Alice wants to sign two bits with the same public key, either together
or in consecutive rounds. She samples a fresh pair \(x_{r,0},x_{r,1}\) for
each \(r\in\{1,2\}\). Given a public hash function \(\mathcal H\), she computes
\[
\begin{aligned}
 E_1 &= \mathcal H[\RDM(x_{1,0})\parallel\RDM(x_{1,1})],\\
 E_2 &= \mathcal H[\RDM(x_{2,0})\parallel\RDM(x_{2,1})].
\end{aligned}
\]
Here \(\parallel\) denotes concatenation. Alice encodes each array row by row
using a fixed number of bits per entry. She publishes \(F=\mathcal H[E_1\parallel E_2]\).
We discuss the properties we need from \(\mathcal H\) in Section~\ref{sec:discussion}.

\begin{center}
\begin{tikzpicture}[x=1.28cm,y=.77cm,
  junction/.style={circle,draw=black!75,fill=white,minimum size=8mm,inner sep=1pt},
  wire/.style={draw=black!72,line width=.7pt,line cap=round},
  round label/.style={font=\small\upshape}]
  \coordinate (root) at (0,2.55);
  \coordinate (left) at (-2.9,1.25);
  \coordinate (right) at (2.9,1.25);
  \coordinate (c0) at (-4.35,0);
  \coordinate (c1) at (-1.45,0);
  \coordinate (d0) at (1.45,0);
  \coordinate (d1) at (4.35,0);

  \draw[teal!27,line width=5.3pt,line cap=round,line join=round] (c0)--(left)--(root);
  \draw[wire] (c0)--(left)--(root)--(right)--(d1) (c1)--(left) (d0)--(right);
  \node[junction] at (root) {\(F\)};
  \node[junction] at (left) {\(E_1\)};
  \node[junction] at (right) {\(E_2\)};
  \node[anchor=south,inner sep=0pt] at (0,3.19) {Public key \(F=\mathcal{H}[E_1\parallel E_2]\)};

  \foreach \point/\r/\bit in {c0/1/0,c1/1/1,d0/2/0,d1/2/1}{
    \fill[black!80] (\point) circle (1.45pt);
    \node[anchor=north,inner ysep=3.5pt] at (\point) {\(\RDM(x_{\r,\bit})\)};
  }
  \foreach \x/\roundnumber in {-2.9/1,2.9/2}{
    \draw[black!30,line width=.45pt] (\x-1.45,-.82)--(\x+1.45,-.82);
    \node[round label,anchor=north,inner ysep=3pt] at (\x,-.82) {Round \roundnumber};
  }
\end{tikzpicture}
\end{center}

\begin{protocol}{Two signing rounds}
\begin{itemize}
  \renewcommand{\labelitemi}{\(\bullet\)}
  \setlength{\itemsep}{3pt}
  \item \textbf{Round \(1\) signature.} Alice sends \(b\), \(x_{1,b}\),
  \(\RDM(x_{1,0})\), \(\RDM(x_{1,1})\), and \(E_2\).
  \item \textbf{Round \(2\) signature.} Alice sends \(b\), \(x_{2,b}\),
  \(\RDM(x_{2,0})\), \(\RDM(x_{2,1})\), and \(E_1\).
  \item \textbf{Verification.} In round \(r\), Bob checks \(x_{r,b}\)
  against the array for \(b\) as in the one-bit protocol. He hashes the two
  arrays Alice sent to recover \(E_r\). He accepts if the check passes and
  \(\mathcal H[E_1\parallel E_2]=F\).
\end{itemize}
\end{protocol}

\subsection{Multi-bit signatures}
Let \(k\) now denote the number of signing rounds. For each round \(r\),
Alice samples an independent pair \(x_{r,0},x_{r,1}\) and computes
\[
 E_r=\mathcal H[\RDM(x_{r,0})\parallel\RDM(x_{r,1})].
\]
She hashes adjacent pairs up the tree and publishes the root \(F\).
If needed, she pads the tree to the next power of two with unused pairs.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[y=.83cm,
  digest/.style={circle,draw=black!75,fill=white,minimum size=8mm,
                 inner sep=1.1pt,line width=.65pt},
  edge line/.style={draw=black!75,line width=.7pt,line cap=round},
  path glow/.style={draw=teal!27,line width=5.1pt,line cap=round,line join=round},
  round label/.style={font=\small\upshape}]
  \coordinate (root) at (0,3.75);
  \coordinate (left) at (-4.00,1.98);
  \coordinate (right) at (4.00,1.98);
  \foreach \name/\x in {a/-5.97,b/-2.04,c/2.04,d/5.97}{
    \coordinate (\name) at (\x,.66);
    \coordinate (\name-zero) at (\x-.96,-.43);
    \coordinate (\name-one) at (\x+.96,-.43);
  }

  \foreach \side in {left,right}{
    \path (root)--(\side) coordinate[pos=.28] (\side-high)
                          coordinate[pos=.66] (\side-low);
  }
  \draw[path glow] (a-zero)--(a)--(left)--(left-low);
  \draw[path glow] (left-high)--(root);
  \foreach \side in {left,right}{
    \draw[edge line] (root)--(\side-high) (\side-low)--(\side);
    \draw[edge line,dash pattern=on .4pt off 3pt] (\side-high)--(\side-low);
  }
  \draw[edge line] (a)--(left)--(b) (c)--(right)--(d);
  \foreach \name in {a,b,c,d}
    \draw[edge line] (\name-zero)--(\name)--(\name-one);

  \node[digest] at (root) {\(F\)};
  \node[anchor=south] at (0,4.20) {Public key \(F\)};
  \foreach \side in {left,right}
    \node[digest] at (\side) {\(\mathcal H\)};
  \node at (0,.66) {\(\cdots\)};

  \foreach \name/\x/\r in {a/-5.97/1,b/-2.04/2,c/2.04/{k-1},d/5.97/k}{
    \node[digest] at (\name) {\(E_{\r}\)};
    \foreach \tip/\bit in {zero/0,one/1}{
      \fill[black!80] (\name-\tip) circle (1.45pt);
      \node[anchor=north,align=center,font=\footnotesize,inner sep=5pt] at (\name-\tip)
        {\(\RDM\)\\[-2pt]\((x_{\r,\bit})\)};
    }
    \draw[black!32,line width=.45pt] (\x-1.58,-1.60)--(\x+1.58,-1.60);
    \node[round label,anchor=north,inner ysep=3pt] at (\x,-1.60) {Round \(\r\)};
  }
\end{tikzpicture}
\caption{The Merkle tree for \(k\) signing rounds. The shaded path shows how Alice signs \(0\) in round~\(1\).
Dotted edges stand for omitted levels.}
\label{fig:k-round-tree}
\end{figure}

\begin{protocol}{Signing with the full tree}
\begin{itemize}
  \renewcommand{\labelitemi}{\(\bullet\)}
  \setlength{\itemsep}{3pt}
  \item \textbf{Round \(r\) signature.} Alice sends \(r\), \(b\), \(x_{r,b}\),
  \(\RDM(x_{r,0})\), \(\RDM(x_{r,1})\), and the sibling hashes on the
  path from \(E_r\) to \(F\).
  \item \textbf{Verification.} Bob checks \(x_{r,b}\) against the array for
  \(b\) as in the one-bit protocol. He hashes the two arrays Alice sent
  to recover \(E_r\), then uses \(r\) to place each sibling hash on the
  left or right. He accepts if the check passes and he recovers \(F\).
\end{itemize}
\end{protocol}

To sign a string in one round, Alice samples a fresh pair of descriptions
for each bit position. She hashes all the \(\RDM\) arrays in bit order to get
\(E_r\). She sends \(r\), the string, the full row of arrays, the description
for each signed bit, and one set of sibling hashes. Bob checks each
description and uses the same \(\lceil\log_2 k\rceil\) sibling hashes to
recover \(F\).

\clearpage
\section{Discussion}\label{sec:discussion}

\textbf{Hashing.} The hash function \(\mathcal H\) and its parameters are
public. We need two properties.

\begin{enumerate}
  \renewcommand{\labelenumi}{(\roman{enumi})}
  \setlength{\itemsep}{3pt}
  \item \textbf{Compression.} The hash value should be shorter than its
  input. This can be achieved by standard techniques, using universal hash functions~\cite{toeplitz, carterwegman79}.
 
  \item \textbf{Binding.} Once Alice publishes the Merkle root \(F\), it
  should be hard to make a different row of \(\RDM\) arrays pass verification
  for the same round. Otherwise, Eve could substitute her own arrays and
  sign a message using the corresponding descriptions.
\end{enumerate}

The binding requirement motivates an additional assumption.

\begin{assumption}[Binding of the $\RDM$-based hash]\label{ass:binding}
No quantum polynomial-time adversary given the public hash function,
an honestly generated root \(F\), and any signatures Alice issued in past
rounds can find, with nonnegligible probability, a valid path from \(F\)
to a row of \(\RDM\) arrays that differs from Alice's row for the same round.
\end{assumption}

\textbf{Security.} Eve forges a signature if Bob accepts a message that
Alice did not sign in that round. Eve must either find an admissible
description that matches an unopened \(\RDM\) array or substitute a different
row of arrays. Assumptions~\ref{ass:inverse} and~\ref{ass:binding} rule out
these two possibilities, respectively, except with negligible probability.

\textbf{Signing capacity.} A \(\lambda\)-bit public key \(F\) can authenticate
\(\operatorname{poly}(\lambda)\) message bits in total. Alice can sign them
in one round or spread them across several rounds. 

\textbf{Experimental implementation.} A natural next step is to implement the
scheme experimentally. The appeal of this scheme is that \WJL{it requires to prepare only initial product states, forward time evolution by a geometrically local Hamiltonian, and single-site measurements on a log-sized subsystem. Promising experimental platforms include optical lattices~\cite{Oppong2022}, Rydberg atom arrays~\cite{Datla2026}, and superconducting qubit ladders~\cite{Shi2024}.}
In this regard, an open question is how experimental noise degrades security.

\textbf{Extensions.} In Appendix~\ref{app:qpke}, we show how to obtain
public-key encryption with quantum public keys from our multi-use digital
signatures, following Goldin and Morimae~\cite{gm26}.

\section*{Acknowledgements}
SG thanks Bill Fefferman, Henry Yuen, Soonwon Choi, Ryan Sweke, Kabir Tomer, and Jose Carrasco for helpful discussions. SG also acknowledges help from GPT 6.2 Astra in greatly simplifying the presentation of the scheme. PN thanks all the models that contributed to instantiation and analysis of the scheme. WL thanks Soonwon Choi and S\'aul Pilatowsky-Cameo for helpful discussions. WL also acknowledges support from the Global Partnership Program of Leading Universities in Quantum Science and Technology (RS-2025-08542968) through the National Research Foundation of Korea, funded by the Korean government (Ministry of Science and ICT), as well as access to Google Antigravity to accelerate scientific workflows and to the ChatGPT for Academic Researchers program. 

\begingroup
\small
\linespread{1.04}\selectfont

\endgroup

\clearpage
\appendix
\section{Public-key encryption from multi-use digital signatures}\label{app:qpke}

Say Bob wants to send Alice one secret bit in each of \(k\) rounds.
He uses the same classical public key \(F\) to verify Alice's signatures
and a fresh quantum public key to encrypt each bit.

We adapt the construction and security argument of Goldin and
Morimae~\cite[Section~5]{gm26}, who start from one-shot signatures.
The phase encoding and Hadamard measurement follow \cite{mw24} and \cite{kmny24}.

\textbf{Which signatures do we use?}
Consider the Merkle tree in Section~\ref{sec:protocols}.
In round \(r\), let \(\sigma_b\) denote Alice's signature for bit \(b\).
It consists of \(x_{r,b}\), the two arrays \(\RDM(x_{r,0})\) and
\(\RDM(x_{r,1})\), and the sibling hashes needed to recover \(F\).
Alice uses the two signatures only to prepare one quantum
key.\footnote{We encode both signatures as bit strings of the same length.}

\begin{protocol}{Sending one secret bit in round \(r\)}
\begin{itemize}
  \renewcommand{\labelitemi}{\(\bullet\)}
  \setlength{\itemsep}{3pt}
  \item \textbf{Alice prepares the key.} Alice chooses a fresh, uniformly
  random bit \(a_r\). She sends Bob \(r\) and one copy of
  \[
    \frac{\ket{0,\sigma_0}+(-1)^{a_r}\ket{1,\sigma_1}}{\sqrt 2}.
  \]
  She keeps \(a_r,\sigma_0,\sigma_1\).
  \item \textbf{Bob verifies the key.} Bob rejects if \(r\) is outside
  \(\{1,\ldots,k\}\). On each branch \(\ket{b,\sigma}\), he checks
  whether \(\sigma\) is a valid signature for bit \(b\) in round \(r\)
  under \(F\). He does this in superposition, reads only the pass or fail
  bit, and reverses the computation. If the check fails, he aborts.
  \item \textbf{Bob encrypts his bit \(m\).} If \(m=1\), he applies \(Z\)
  to the first qubit. If \(m=0\), he leaves it unchanged. He measures
  both registers in the Hadamard basis and sends Alice \((r,c,d)\),
  where \(c\) is the outcome on the first qubit and \(d\) is the string
  of remaining outcomes.
  \item \textbf{Alice decrypts.} She recovers \(m\) by computing
  \[
    a_r\oplus c\oplus\langle d,\sigma_0\oplus\sigma_1\rangle,
  \]
  where the inner product is modulo \(2\).
\end{itemize}
\end{protocol}

\textbf{Why Alice recovers the bit.}
Bob keeps the input registers intact and defers all measurements until
the final check. Reversing the check restores an honest key up to negligible
error, since the discarded part has norm equal to the square root of the
rejection probability. For the original key, the amplitude of \((c,d)\)
after encoding \(m\) is proportional to
\[
  (-1)^{\langle d,\sigma_0\rangle}
  +(-1)^{a_r+m+c+\langle d,\sigma_1\rangle}.
\]
The signs cancel unless \(a_r\oplus c\oplus\langle d,\sigma_0\oplus\sigma_1\rangle=m\).
Hence Alice recovers \(m\) except with negligible probability.

\begin{minipage}{\linewidth}
Let \(k\) be polynomial in the security parameter. Eve may receive all
\(k\) quantum public keys, choose a round, and send Bob any state she likes.
Let \(p_m\) be the probability that Eve outputs \(1\) when Bob's bit is \(m\),
including runs in which Bob aborts.

\begin{theorem}\label{thm:qpke}
If Eve can distinguish an encryption of \(0\) from an encryption of \(1\)
with advantage \(\Delta=|p_0-p_1|\) in quantum polynomial time, then we can
use her to forge a signature in quantum polynomial time with probability
at least \(\Delta^2/4\). By the unforgeability of the signature scheme,
Eve's distinguishing advantage is therefore negligible.
\end{theorem}
\end{minipage}

\begin{proof}
Let \(\ket{K_r}\) be Alice's quantum key in round \(r\). Averaging over her
secret bit \(a_r\) gives
\[
  \mathbb E_{a_r}\!\left[\ket{K_r}\!\langle K_r\rvert\right]
  =\frac12\sum_{b=0}^1 \ket{b,\sigma_b}\!\langle b,\sigma_b\rvert .
\]
We can thus simulate all \(k\) keys independently. In each round, we
choose a uniform bit \(b_r\), request its signature, and send Eve
\(\ket{b_r,\sigma_{b_r}}\).

Fix the simulated keys and the round \(r\) Eve chooses. Up to a global
sign, Bob's encoding acts on the unnormalized accepted state as follows.
\[
  \underbrace{u}_{\text{label }b_r}
  +\underbrace{v}_{\text{label }1-b_r}
  \ \xrightarrow{\ \text{encode }m\ }\ u+(-1)^m v,
  \qquad \langle u,v\rangle=0.
\]
Here \(u\) and \(v\) include Eve's registers and all work registers.
Bob's check preserves the input strings, so measuring them first gives
a signature for the unqueried bit with success probability
\[
  q=\Pr[\text{Bob accepts and the measured label is }1-b_r]
   =\mathbb E\|v\|^2 .
\]

Rejection is independent of \(m\). By the trace distance bound and
Cauchy--Schwarz,
\[
  \Delta=|p_0-p_1|
  \leq \mathbb E\bigl\|uv^\dagger+vu^\dagger\bigr\|_1
  = 2\mathbb E[\|u\|\|v\|]
  \leq 2\sqrt q .
\]
Thus \(q\geq\Delta^2/4\). Since \(q\) is negligible by unforgeability,
so is \(\Delta\).
\end{proof}

\textbf{Other multi-use signatures.}
The same argument applies to other unforgeable schemes with classical
signatures and coherent public verification. Alice can sign \((r,0)\)
and \((r,1)\) directly if she can generate both signatures independently. If signing
updates her private state, she generates two fresh key pairs in round \(r\)
and signs \((r,v_0,v_1)\) once with her long-term key, where \(v_0,v_1\)
are the fresh public keys. She sends this certificate and both public keys
along with the quantum state. On branch \(b\), she uses a signature on \(b\)
under the key corresponding to \(v_b\). Bob checks the certificate, then
verifies each branch using \(v_b\).

An accepted certificate for a different pair would forge Alice's long-term
signature. For the certified pair, a valid signature on the unqueried
branch would be a forgery under its fresh public key. Guessing the round in
advance costs a factor of at most \(k\), which is polynomial.

\end{document}